\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Quartic and Octic Character Autocorrelations on Elliptic Curves with j = 1728},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\ub}{\_\allowbreak{}}
\newcommand{\slb}{/\allowbreak{}}

\title{\Large\textbf{Quartic and Octic Character Autocorrelations}\\
\Large\textbf{on Elliptic Curves with $j = 1728$}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
ORCID: \href{https://orcid.org/0009-0002-1182-9992}{\texttt{0009-0002-1182-9992}}\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $p > 3$ be a prime and let $E_D : Y^2 = X^3 + D X$ ($D \in \F_p^\times$) be a prime-field elliptic curve with $j$-invariant $1728$ and distinguished $2$-torsion point $T_2 = (0, 0)$. For any primitive multiplicative character $\chi_m : \F_p^\times \to \mu_m$ ($m \in \{2, 4, 8\}$, $m \mid (p - 1)$) and any shift $Q = (a, b) \in E_D(\F_p) \setminus \{\calO\}$, we determine the exact algebraic and arithmetic structure of the abscissa autocorrelation
\[
  A_m^{(D)}(Q) \;:=\; \sum_{\substack{P \in E_D(\F_p) \setminus \{\calO, -Q\} \\ x(P) \ne 0,\; x(P + Q) \ne 0}} \chi_m\bigl(x(P)\bigr)\,\overline{\chi_m\bigl(x(P + Q)\bigr)}.
\]
Starting from the exact rational-square chord law $x(P)/x(P + Q) = g_Q(P)^2 / a$ with $g_Q(P) = (a y + b x)/(a x - D)$, we eliminate $x$ along $g_Q(P) = s$ to obtain a separable weighted-palindromic quartic $F_4(s) = (a s^2 - 2 b s + a^2)^2 - 4 a D s^2$ of discriminant $-16384\, a^{12} D^3$ governing all finite-order autocorrelations on $E_D$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact Quartic Split and Repeated-Root Exception (Theorem~\ref{thm:quartic}):} For $p \equiv 1 \pmod 4$ and $a \ne 0$, $A_4^{(D)}(Q) = 0$ identically whenever $\leg{a}{p} = -1$ (including $2$-torsion points $b = 0$ where the auxiliary quadratic $u^2 - 4 a u - 4 D = 0$ acquires a repeated $\F_p$-root $u = 2a$, refuting an unguarded root-sum formula already at $p = 5, D = 1, Q = (2, 0)$). Whenever $a = r^2$ ($r \in \F_p^\times$), $A_4^{(D)}(Q) = -a_p(E_{Q,+}^{(r)}) - a_p(E_{Q,-}^{(r)}) \in \Z$ splits onto two explicit Weierstrass elliptic curves $E_{Q,\pm}^{(r)} : W^2 = Z^3 + u_\pm Z^2 + D Z$ with $u_\pm = 2(a \pm b/r)$ (each separately $2$-isogenous to $Y^2 = X((X - u_\pm)^2 - 4D)$, though $E_{Q,+}^{(r)}$ and $E_{Q,-}^{(r)}$ are not in general isogenous to each other), independently of $\chi_4$ and $\pm r$.
\item \textbf{Exact Octic Genus-$2$ / Genus-$4$ Dichotomy and Non-Isomorphic Sign Isogeny (Theorem~\ref{thm:octic}):} For $p \equiv 1 \pmod 8$ and $a = r^2$, $A_8^{(D)}(Q) = -a_p(H_{Q,r}) \in \Z$ is the negative Frobenius trace of the smooth genus-$2$ hyperelliptic curve $H_{Q,r} : Y^2 = t\,h_{4,r}(t)$, where $h_{4,r}(t) = (a r(t^2 - 4t + 2) - 2b)^2 - 4aD$ has discriminant $32768\,r^{26}(\beta + r^2) D^2$ ($\beta = b/r$). Via Kani--Rosen decomposition of an $\F_p$-isomorphism $\calC_r \cong_{\F_p} \calC_{-r}$ of genus-$4$ Klein-four covers, we prove that $\Jac(H_{Q,r})$ and $\Jac(H_{Q,-r})$ are always $\F_p$-isogenous with identical $L$-polynomials even though $H_{Q,r}$ and $H_{Q,-r}$ are generically geometrically non-isomorphic: setting $u = \beta/a$, the half-normalized Clebsch transvectant ratio $R(u) = I_2^2/I_4 = \frac{225(u + 1)(u + 7)^2}{16(3 u^3 + 95 u^2 + 169 u + 117)}$ satisfies $R(u) \ne R(-u)$ outside $u = 0$ and at most $10$ exceptional values (witnessed by $31 \not\equiv 39 \pmod{41}$ at $p = 41, D = 2, Q = (9, 3)$). Whenever $\leg{a}{p} = -1$, $A_8^{(D)}(Q) = -\frac{s(a)}{\sqrt{2}}\,a_p(\calH_Q) \in \Z\sqrt{2}$ reduces to the smooth genus-$4$ curve $\calH_Q : Y^2 = w\,F_4(w^2)$, with $s(a) = \sgn(\operatorname{Re}\overline{\chi_8(a)}) \in \{\pm 1\}$ and $a_p(\calH_Q) \in 2\Z$.
\item \textbf{Howe--Zhu Absolute Simplicity, Maximal $D_4$ Witnesses, and Geometric-Splitting Obstructions (Theorem~\ref{thm:howe_zhu}):} Applying Howe--Zhu's criterion to $L(H_{Q,r}, T)$, we exhibit $58$ canonical ordinary shifts (realizing $25$ distinct $(p, a_1, a_2)$ triples) across $p \in \{17, 41, 73\}$ (covering both square and nonsquare $D$) whose Jacobians are absolutely simple with full dihedral Weyl Galois group $D_4 = W(C_2)$, while isolating genuine $\F_p$-simple but geometrically splitting counterexamples at $p = 41$ ($Q = (21, 18)$ on $E_2$ splitting over $\F_{41^2}$; $Q = (18, 8)$ on $E_3$ splitting over $\F_{41^4}$) and torsion saturation on $E_1(\F_{17})$.
\item \textbf{Zero-Pole-Crossing $4 \times 4$ Cartier--Manin Recurrences (Theorem~\ref{thm:bgs}):} For $p = 8k + 1$, both $a_p(H_{Q,r}) \bmod p$ (two passes up to $4k$) and $a_p(\calH_Q) \bmod p$ (a single weighted-palindromic pass up to $6k$) obey pole-free $4$-term recurrences over $\F_p$, yielding exact signed recovery via Bostan--Gaudry--Schost in $\widetilde{O}(p^{1/2})$ bit operations unconditionally for $p > 64$ (square branch, and also the nonsquare branch via parity halving $a_p(\calH_Q) \in 2\Z$, or $p > 256$ by naive centered lifting).
\end{enumerate}
Six standalone zero-import, empty-axiom (\texttt{[]}) Lean~4.37.1 leaf modules ($37$ exported theorems) formalize selected polynomial, cyclotomic, and arithmetic components, complemented by an exact-cyclotomic Python verifier (zero floating-point roots of unity, $7{,}802$ quartic and $3{,}892$ octic shifts including $T_2$).
\end{abstract}

\noindent\textbf{MSC 2020 / Subject Areas:} Number Theory (\texttt{math.NT}: 11G20, 11T24, 14H40, 14G15); Algebraic Geometry (\texttt{math.AG}: 14H45, 14K02); Symbolic Computation (\texttt{cs.SC}).

\section{Introduction}
\label{sec:intro}

Multiplicative character autocorrelations of coordinates along elliptic-curve translations provide an arithmetic testing ground linking exponential sums over curves~\cite{weil1948courbes,deligne1980weil2,katz1999random} to explicit coverings, Jacobian decompositions~\cite{kani1989idempotent}, and effective point counting~\cite{bostan2007linear,harvey2014counting}. On curves with $j$-invariant $0$ ($Y^2 = X^3 + D$), the companion study~\cite{barton2026g18} showed that cubic character autocorrelations $\sum \chi_3(x(P))\overline{\chi_3(x(P + Q))}$ collapse via a $G_{18}$-invariant fiber model onto rational elliptic curves and Halphen--Gauss--Manin differential equations. In the present paper, we develop the parallel theory for the second exceptional CM family in characteristic $> 3$ (having geometric automorphism order $4$, alongside $j = 0$ of order $6$), namely the prime-field curves
\begin{equation}
\label{eq:ED_def}
  E_D \;:\; Y^2 \;=\; X^3 + D X, \qquad D \in \F_p^\times, \qquad j(E_D) = 1728,
\end{equation}
over primes $p > 3$. Because $E_D$ carries the distinguished rational $2$-torsion point $T_2 = (0, 0)$ with translation involution $x(P + T_2) = D / x(P)$, the abscissa coordinate $x$ is naturally aligned with $2$-power multiplicative characters $\chi_m : \F_p^\times \to \mu_m \subset \C^\times$ ($m = 2, 4, 8$, extended by $\chi_m(0) = 0$) whenever $m \mid (p - 1)$.

For any nonidentity shift $Q = (a, b) \in E_D(\F_p) \setminus \{\calO\}$, consider the abscissa autocorrelation
\begin{equation}
\label{eq:Am_def}
  A_m^{(D)}(Q) \;:=\; \sum_{\substack{P \in E_D(\F_p) \setminus \{\calO, -Q\} \\ x(P) \ne 0,\; x(P + Q) \ne 0}} \chi_m\bigl(x(P)\bigr)\,\overline{\chi_m\bigl(x(P + Q)\bigr)} \;\in\; \Z[\zeta_m].
\end{equation}
The structural origin of every result in this paper is an elementary but remarkably rigid algebraic identity (Lemma~\ref{lem:rational_square}): for every $Q = (a, b)$ with $a \ne 0$, the ratio of translated abscissas is $a^{-1}$ times the square of a single rational function $g_Q(P) = (a y + b x)/(a x - D) \in \F_p(E_D)$. That single rational square forces a complete hierarchy across $m = 2, 4, 8$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item At $m = 2$, $g_Q(P)^2$ is invisible to the Legendre symbol $\chi_2$, locking $A_2^{(D)}(Q) = \leg{a}{p}(\#E_D(\F_p) - 4)$ for every $a \ne 0$ (Proposition~\ref{prop:quadratic_and_t2}).
\item At $m = 4$ ($p \equiv 1 \pmod 4$), $\chi_4(g_Q(P)^2) = \chi_2(g_Q(P))$ turns $A_4^{(D)}(Q)$ into a Legendre character sum along the separable weighted-palindromic quartic $F_4(s) = (a s^2 - 2 b s + a^2)^2 - 4 a D s^2$ ($\Disc_s(F_4) = -16384\, a^{12} D^3$). The involution $s \mapsto a/s$ forces $A_4^{(D)}(Q) = 0$ identically whenever $\leg{a}{p} = -1$, while splitting $A_4^{(D)}(Q) = -a_p(E_{Q,+}^{(r)}) - a_p(E_{Q,-}^{(r)})$ onto two explicit elliptic curves $E_{Q,\pm}^{(r)}$ (each individually $2$-isogenous to an auxiliary curve $E'_{Q,\pm}$, though not in general isogenous to each other) whenever $a = r^2$ (Theorem~\ref{thm:quartic}). We also identify a subtle pitfall at $2$-torsion shifts $b = 0$: the auxiliary quadratic $u^2 - 4 a u - 4 D = 0$ acquires a repeated $\F_p$-root $u = 2a$ even when $\leg{a}{p} = -1$, refuting any unguarded root-sum formula (already at $p = 5, D = 1, Q = (2, 0)$, where $-2 a_5(E_4) = 4 \ne 0 = A_4^{(1)}(Q)$).
\item At $m = 8$ ($p \equiv 1 \pmod 8$), $\chi_8(g_Q(P)^2) = \chi_4(g_Q(P))$ produces a sharp genus-$2$ versus genus-$4$ dichotomy governed by $\leg{a}{p}$ (Theorem~\ref{thm:octic}). When $a = r^2$, a pure-$\F_p$ Klein-four quotient of $Y^2 = w\, F_4(r w^2)$ reduces $A_8^{(D)}(Q) = -a_p(H_{Q,r}) \in \Z$ to a smooth genus-$2$ hyperelliptic curve $H_{Q,r} : Y^2 = t\, h_{4,r}(t)$. Choosing the opposite square root $-r$ produces a generically geometrically non-isomorphic genus-$2$ curve $H_{Q,-r}$ (proved explicitly via the closed-form Clebsch transvectant ratio $R(u) = I_2^2/I_4$ in $u = \beta/a$, and witnessed at $p = 41, D = 2, Q = (9, 3)$), yet we prove unconditionally that $\Jac(H_{Q,r})$ and $\Jac(H_{Q,-r})$ are always $\F_p$-isogenous via an $\F_p$-isomorphism of their genus-$4$ covers and Kani--Rosen decomposition. When $\leg{a}{p} = -1$, $A_8^{(D)}(Q) = -\frac{s(a)}{\sqrt{2}}\,a_p(\calH_Q) \in \Z\sqrt{2}$ reduces to the smooth genus-$4$ hyperelliptic curve $\calH_Q : Y^2 = w\, F_4(w^2)$, whose trace is always even.
\item Structurally, applying Howe--Zhu's absolute-simplicity theorem~\cite[Theorem~6]{howe2002existence} to $H_{Q,r}$ yields a finite census of $58$ certified canonical ordinary absolutely simple $D_4 = W(C_2)$ pairs (realizing $25$ distinct $(p, a_1, a_2)$ Frobenius triples) across $p \in \{17, 41, 73\}$ covering both square and nonsquare $D$, while exposing explicit $\F_p$-simple but geometrically splitting obstructions at $p = 41$ over both quadratic ($d = 2$) and quartic ($d = 4$) extensions (Theorem~\ref{thm:howe_zhu}).
\item Algorithmically, because $h_{4,r}$ and $F_4$ have degree $4$, the Cartier--Manin congruences for both $a_p(H_{Q,r})$ (up to index $4k < p$) and $a_p(\calH_Q)$ (a single weighted-palindromic pass up to index $6k < p$) avoid every $p$-divisible denominator in their $4$-term logarithmic-derivative recurrences, enabling exact signed recovery in $\widetilde{O}(p^{1/2})$ bit operations via Bostan--Gaudry--Schost~\cite[Theorems~14 and~15]{bostan2007linear} for $p > 64$ on both branches (using parity halving $a_p(\calH_Q) \in 2\Z$ on the nonsquare branch, or $p > 256$ by naive centered lifting) without lifting to $\Z/p^2\Z$ (Theorem~\ref{thm:bgs}).
\end{itemize}

Section~\ref{sec:fiber} establishes the rational-square law, fiber elimination, and separability of $F_4$. Sections~\ref{sec:quartic} and~\ref{sec:octic} prove Theorems~\ref{thm:quartic} and~\ref{thm:octic}. Section~\ref{sec:howe_zhu_bgs} proves Theorems~\ref{thm:howe_zhu} and~\ref{thm:bgs} and reports empirical fourth-moment diagnostics. Section~\ref{sec:verification} documents the six zero-import Lean~4.37.1 leaf modules ($37$ theorems, \texttt{[]} axioms) and the exact-cyclotomic Python verification suite.

\section{Rational-Square Chord Law and Separable Quartic Fiber Elimination}
\label{sec:fiber}

Throughout this section, let $p > 3$ be prime, $D \in \F_p^\times$, and $E_D : Y^2 = X^3 + D X$ over $\F_p$. Every algebraic identity below holds in arbitrary commutative rings (and is formalized polymorphically over arbitrary commutative rings in \texttt{RationalSquareAndInvolutions.lean} and \texttt{FiberEliminationAndSeparability.lean}).

\begin{lemma}[Rational-Square Chord Identity and Dual-Chart Involution]
\label{lem:rational_square}
Let $P = (x, y)$ and $Q = (a, b)$ lie on $E_D : Y^2 = X^3 + D X$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Translation by $T_2 = (0, 0)$:} For every $P = (x, y) \in E_D \setminus \{\calO, T_2\}$, $P + T_2 = (D/x,\; -D y / x^2)$, whence $x(P)\,x(P + T_2) = D$.
\item \emph{Dual-chart norm identity:} For any $P = (x, y), Q = (a, b) \in E_D$,
\begin{equation}
\label{eq:dual_chart}
  (a y + b x)(a y - b x) \;=\; a x (x - a)(a x - D).
\end{equation}
\item \emph{Rational-square chord and tangent-doubling law:} Suppose $a \ne 0$, and define the rational function
\begin{equation}
\label{eq:gQ_def}
  g_Q(P) \;:=\; \frac{a y + b x}{a x - D} \;=\; \frac{a x (x - a)}{a y - b x} \;\in\; \F_p(E_D).
\end{equation}
Then for every $P \in E_D(\F_p) \setminus \{\calO, T_2, -Q, T_2 - Q\}$, $g_Q(P) \in \F_p^\times$ is well-defined and nonzero (extending regularly at $P = T_2 + Q$ when $b \ne 0$ to $g_Q(T_2 + Q) = (a^2 - D)/(2b)$ via the second expression in~\eqref{eq:gQ_def}), and satisfies
\begin{equation}
\label{eq:rat_square_law}
  \frac{x(P)}{x(P + Q)} \;=\; \frac{g_Q(P)^2}{a}.
\end{equation}
Moreover, the affine involution $\iota_Q(P) := -P - Q$ acts on $g_Q$ by $g_Q(\iota_Q(P)) = a / g_Q(P)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The line through $(0, 0)$ and $(x, y)$ has slope $\lambda = y / x$, giving $x(P + T_2) = y^2/x^2 - x = (x^3 + D x)/x^2 - x = D/x$ and $y(P + T_2) = \lambda(x - D/x) - y = -D y / x^2$.

(2) Using $y^2 = x^3 + D x$ and $b^2 = a^3 + D a$, we compute directly:
\[
  (a y + b x)(a y - b x) \;=\; a^2 y^2 - b^2 x^2 \;=\; a^2(x^3 + D x) - (a^3 + D a) x^2 \;=\; a x (x - a)(a x - D).
\]

(3) For $P \ne \pm Q$, the chord formula gives $x(P + Q) = \bigl(\frac{y - b}{x - a}\bigr)^2 - x - a$. Clearing denominators and using $y^2 = x^3 + D x$ and $b^2 = a^3 + D a$ yields the exact polynomial identity
\begin{equation}
\label{eq:cleared_chord}
  \bigl((y - b)^2 - (x + a)(x - a)^2\bigr)(a y + b x)^2 \;=\; a x (x - a)^2 (a x - D)^2.
\end{equation}
Indeed, expanding $(y - b)^2 - (x + a)(x - a)^2 = (x^3 + D x) + (a^3 + D a) - 2 b y - (x^3 - a x^2 - a^2 x + a^3) = a x^2 + a^2 x + D x + D a - 2 b y = (x + a)(a x + D) - 2 b y$, and multiplying by $(a y + b x)$ gives
\begin{align*}
  \bigl((x + a)(a x + D) - 2 b y\bigr)(a y + b x)
  &\;=\; a y \bigl(a x^2 + (a^2 + D) x + a D\bigr) - 2 a b (x^3 + D x) \\
  &\qquad + b x\bigl(a x^2 + (a^2 + D) x + a D\bigr) - 2 b^2 x y \\
  &\;=\; (x - a)(a x - D)(a y - b x),
\end{align*}
using $b^2 = a(a^2 + D)$ to collect the $y$-coefficient as $a(a x^2 - (a^2 + D) x + a D) = a(x - a)(a x - D)$ and the non-$y$ term as $-a b x^3 + b (a^2 + D) x^2 - a b D x = -b x(x - a)(a x - D)$. Multiplying both sides once more by $(a y + b x)$ and applying~\eqref{eq:dual_chart} yields~\eqref{eq:cleared_chord}. In the function field $\F_p(E_D)$, dividing~\eqref{eq:cleared_chord} by $(x - a)^2 (a y + b x)^2$ establishes the rational-function identity~\eqref{eq:rat_square_law} identically, which therefore evaluates at every regular point $P \in E_D(\F_p) \setminus \{\calO, T_2, -Q, T_2 - Q\}$ (including the removable pole $P = T_2 + Q$ via the second chart in~\eqref{eq:gQ_def} and the tangent point $P = Q$). Explicitly at $P = Q$ (whenever $P = Q$ lies outside $\{\calO, T_2, -Q, T_2 - Q\}$, we have $b \ne 0$ since $Q \ne -Q$ and $a^2 \ne D$ since $2Q \ne T_2$, i.e., $Q \ne T_2 - Q$), tangent doubling gives $x(2Q) = \frac{(3 a^2 + D)^2}{4 b^2} - 2 a = \frac{(a^2 - D)^2}{4 b^2}$ while $g_Q(Q) = \frac{2 a b}{a^2 - D}$, so $g_Q(Q)^2 / a = \frac{4 a b^2}{(a^2 - D)^2} = \frac{a}{x(2Q)}$, directly confirming~\eqref{eq:rat_square_law} at $P = Q$.

For well-definedness on $P \notin \{\calO, T_2, -Q, T_2 - Q\}$: the zeros of $a x - D$ are $P = T_2 \pm Q = (D/a,\; \mp D b / a^2)$ by part~(1). At $P = T_2 - Q$, $P + Q = T_2$ has $x(P + Q) = 0$ and is excluded. At $P = T_2 + Q$: if $b = 0$, then $T_2 + Q = T_2 - Q$ is already excluded; if $b \ne 0$, then $a y + b x = 0$ vanishes simultaneously while $a y - b x = -2 D b / a \ne 0$, so by~\eqref{eq:dual_chart} the equivalent formula $g_Q(P) = \frac{a x (x - a)}{a y - b x}$ evaluates regularly to $g_Q(T_2 + Q) = \frac{D(D/a - a)}{-2 D b / a} = \frac{a^2 - D}{2 b}$. Note $a^2 = D$ corresponds to $2Q = T_2$, i.e., $T_2 + Q = -Q$, which is excluded; thus $g_Q(T_2 + Q) \ne 0$ whenever $T_2 + Q \ne -Q$. Finally, if $a y + b x = 0$ for $P \ne T_2 + Q$, then~\eqref{eq:dual_chart} forces $x = 0$ ($P = T_2$) or $x = a$ ($P = -Q$ since $b \ne 0$, or $P = Q = -Q$ if $b = 0$). Hence $g_Q(P) \in \F_p^\times$ throughout $E_D(\F_p) \setminus \{\calO, T_2, -Q, T_2 - Q\}$.

For the involution $\iota_Q(P) = -P - Q$, we have $x(\iota_Q(P)) = x(P + Q)$ and $x(\iota_Q(P) + Q) = x(-P) = x(P)$, so $g_Q(P)\, g_Q(\iota_Q(P)) = \pm a$ in $\F_p(E_D)$ by~\eqref{eq:rat_square_law}. Choosing any geometric fixed point $P_0 \in E_D(\overline{\F}_p)$ of $\iota_Q$ (solving $2 P_0 = -Q$; since $Q \ne \calO, T_2$, none of the four solutions lies in $\{\calO, T_2, -Q, T_2 - Q\}$),~\eqref{eq:rat_square_law} gives $g_Q(P_0)\, g_Q(\iota_Q(P_0)) = g_Q(P_0)^2 = a\, x(P_0)/x(P_0 + Q) = a$ (since $P_0 + Q = -P_0$ has $x(-P_0) = x(P_0)$), selecting the $+a$ sign unconditionally without torsion exceptions (also verified via the cleared Vieta norm in \texttt{FiberEliminationAndSeparability.lean}).
\end{proof}

\begin{proposition}[Quadratic Autocorrelations and $T_2$-Boundary Values]
\label{prop:quadratic_and_t2}
Let $p > 3$ be prime, $D \in \F_p^\times$, and $Q = (a, b) \in E_D(\F_p) \setminus \{\calO\}$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item For $Q = T_2 = (0, 0)$ and every $m \mid (p - 1)$,
\[
  A_2^{(D)}(T_2) \;=\; \leg{D}{p}\bigl(\#E_D(\F_p) - 2\bigr), \qquad
  A_m^{(D)}(T_2) \;=\; \overline{\chi_m(D)} \sum_{P \in E_D(\F_p) \setminus \{\calO, T_2\}} \chi_m\bigl(x(P)\bigr)^2.
\]
In particular, with the compatible quartic character $\chi_4 := \chi_8^2$,
\begin{align*}
  A_4^{(D)}(T_2) &\;=\; \overline{\chi_4(D)}\Bigl(-1 - \leg{D}{p}\Bigr) \qquad\qquad\qquad\;\; (p \equiv 1 \pmod 4), \\
  A_8^{(D)}(T_2) &\;=\; \overline{\chi_8(D)} \sum_{P \in E_D(\F_p) \setminus \{\calO, T_2\}} \chi_4\bigl(x(P)\bigr) \qquad (p \equiv 1 \pmod 8).
\end{align*}
\item For every shift $Q = (a, b)$ with $a \ne 0$,
\[
  A_2^{(D)}(Q) \;=\; \leg{a}{p}\bigl(\#E_D(\F_p) - 4\bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Lemma~\ref{lem:rational_square}(1), $x(P + T_2) = D / x(P)$ for every $P \in E_D(\F_p) \setminus \{\calO, T_2\}$, so $\chi_m(x(P))\overline{\chi_m(x(P + T_2))} = \overline{\chi_m(D)}\,\chi_m(x(P))^2$. At $m = 2$, $\chi_2^2 = 1$ gives $\leg{D}{p}(\#E_D(\F_p) - 2)$. At $m = 4$, $\chi_4^2 = \chi_2$, and $\sum_{P \ne \calO, T_2} \chi_2(x(P)) = \sum_{x \in \F_p^\times} \leg{x}{p}\bigl(1 + \leg{x^3 + D x}{p}\bigr) = \sum_{x \in \F_p^\times} \leg{x^2 + D}{p} = -1 - \leg{D}{p}$ because $\sum_{x \in \F_p} \leg{x^2 + D}{p} = -1$ for $D \in \F_p^\times$.

(2) For $a \ne 0$, the four points $\calO, T_2, -Q, T_2 - Q$ are always pairwise distinct (since $Q \notin \{\calO, T_2\}$ and $T_2 \ne \calO$). On every remaining $P \in E_D(\F_p) \setminus \{\calO, T_2, -Q, T_2 - Q\}$, Lemma~\ref{lem:rational_square}(3) gives $g_Q(P) \in \F_p^\times$ and $\chi_2(x(P))\chi_2(x(P + Q)) = \chi_2(g_Q(P)^2 / a) = \leg{a}{p}$.
\end{proof}

We now eliminate $(x, y)$ along the level sets $g_Q(P) = s \in \F_p^\times$ to reduce every higher-order autocorrelation $A_m^{(D)}(Q)$ ($a \ne 0$) to a single one-variable character sum.

\begin{lemma}[Quartic Fiber Elimination, Exact Separability, and Master Fiber Identity]
\label{lem:fiber_elimination}
Let $p > 3$ be prime, $D \in \F_p^\times$, and $Q = (a, b) \in E_D(\F_p)$ with $a \ne 0$. Define the quadratic $m(s) := a s^2 - 2 b s + a^2$ and the quartic polynomial
\begin{equation}
\label{eq:F4_def}
  F_4(s) \;:=\; m(s)^2 - 4 a D s^2 \;=\; (a s^2 - 2 b s + a^2)^2 - 4 a D s^2 \;\in\; \F_p[s].
\end{equation}
Then:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Exact $(a x - D)$-elimination:} Modulo $b^2 = a^3 + D a$,
\begin{equation}
\label{eq:fiber_elim}
  a^2(x^3 + D x) - \bigl((a s - b) x - D s\bigr)^2 \;=\; (a x - D)\bigl(a x^2 - m(s) x + D s^2\bigr).
\end{equation}
\item \emph{Weighted palindrome and unconditional separability:} $F_4$ satisfies $s^4 F_4(a/s) = a^2 F_4(s)$, has nonzero leading coefficient $a^2$ and constant term $a^4$, and has exact discriminant
\begin{equation}
\label{eq:disc_F4}
  \Disc_s(F_4) \;=\; -16384\, a^{12} D^3 \;=\; -2^{14} a^{12} D^3 \;\not\equiv\; 0 \pmod p.
\end{equation}
In particular, $F_4(s)$ is separable of degree $4$ over $\F_p$ for every $p > 2$, $D \in \F_p^\times$, and $Q = (a, b) \in E_D(\F_p)$ with $a \ne 0$.
\item \emph{Exact fiber multiplicity and master sum:} For every $s \in \F_p^\times$, the number of points $P \in E_D(\F_p) \setminus \{\calO, T_2, -Q, T_2 - Q\}$ satisfying $g_Q(P) = s$ equals $1 + \leg{F_4(s)}{p}$ exactly (including the removable pole $P = T_2 + Q$ at $s_* = (a^2 - D)/(2b)$ when $b \ne 0, a^2 \ne D$, which is ramified, i.e.\ $F_4(s_*) = 0$, if and only if $3Q = T_2$). Consequently, for every $m \ge 4$ with $m \mid (p - 1)$,
\begin{equation}
\label{eq:master_fiber}
  A_m^{(D)}(Q) \;=\; \overline{\chi_m(a)} \sum_{s \in \F_p^\times} \chi_m(s^2) \leg{F_4(s)}{p}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Expanding~\eqref{eq:fiber_elim} and replacing $b^2$ by $a^3 + D a$ gives $0$ identically (formalized in \texttt{FiberEliminationAndSeparability.lean}).

(2) Substituting $s \mapsto a / s$ into $m(s)$ gives $s^2 m(a / s) = a^3 - 2 a b s + a^2 s^2 = a\, m(s)$, whence $s^4 F_4(a / s) = (a\, m(s))^2 - 4 a^3 D s^2 = a^2 F_4(s)$. Writing $G_4(s) := F_4(s) / a^2 = s^4 - \frac{4 b}{a} s^3 + \frac{6 a^2}{a} s^2 - 4 b s + a^2$ (using $4 b^2 - 4 a D = 4 a^3$, so the $s^2$-coefficient of $F_4$ is $2 a^3 + 4 b^2 - 4 a D = 6 a^3$), direct Sylvester resultant evaluation over $\Z[a, b, D]/(b^2 - a^3 - D a)$ gives $\Res_s(F_4, F_4') = a^2 \Disc_s(F_4) = -16384\, a^{14} D^3$, proving~\eqref{eq:disc_F4}.

(3) Fix $s \in \F_p^\times$. If $P = (x, y) \in E_D(\F_p) \setminus \{\calO, T_2, -Q, T_2 - Q\}$ has $g_Q(P) = s$, then $(a x - D) s = a y + b x$, so $a y = (a s - b) x - D s$. Substituting into $a^2 y^2 = a^2(x^3 + D x)$ and applying~\eqref{eq:fiber_elim} shows $(a x - D)(a x^2 - m(s) x + D s^2) = 0$. When $a x \ne D$, $x$ is a root of the quadratic $q_s(x) := a x^2 - m(s) x + D s^2 = 0$. When $a x = D$, the only allowed point is $P = T_2 + Q$ (with $b \ne 0$ and $a^2 \ne D$), for which $s = g_Q(T_2 + Q) = (a^2 - D)/(2b) =: s_*$ satisfies $q_{s_*}(D/a) = \frac{D}{a}(D - m(s_*) + a s_*^2) = \frac{D}{a}(D + 2 b s_* - a^2) = 0$, so $x = D/a$ is still a root of $q_{s_*}(x) = 0$.

Conversely, let $x \in \F_p$ be any root of $q_s(x) = 0$ ($s \in \F_p^\times$) and set $y := a^{-1}((a s - b) x - D s) \in \F_p$. By~\eqref{eq:fiber_elim}, $(x, y) \in E_D(\F_p)$. Since $D s^2 \ne 0$, we have $x \ne 0$, so $P \ne T_2$. If $a x \ne D$, then $g_Q(P) = (a y + b x)/(a x - D) = s \ne 0$, which automatically rules out $P = -Q$ (where $a y + b x = 0$) and $P = T_2 - Q$ (where $a x = D$). If $a x = D$, then $0 = q_s(D/a) = \frac{D}{a}(D + 2 b s - a^2)$ forces $b \ne 0$ (since if $b = 0$, then $a^2 = -D \implies D - a^2 = 2 D \ne 0$), $s = s_*$, and $a y = (a s_* - b)(D/a) - D s_* = -D b / a$, so $(x, y) = (D/a, -D b / a^2) = T_2 + Q$ (never $T_2 - Q$), with $g_Q(T_2 + Q) = s_* = s$; moreover $s_* \ne 0$ ensures $a^2 \ne D$, so $T_2 + Q \ne -Q$. Thus the fiber $g_Q^{-1}(s)$ is in exact bijection with the $\F_p$-roots of $q_s(x) = 0$, whose cardinality is $1 + \leg{\Disc_x(q_s)}{p} = 1 + \leg{F_4(s)}{p}$. At the removable pole $s_* = (a^2 - D)/(2b)$, $2 b s_* = a^2 - D$ gives $m(s_*) = a s_*^2 + D$ and $F_4(s_*) = (a s_*^2 + D)^2 - 4 a D s_*^2 = (a s_*^2 - D)^2$; since $x(2Q) = s_*^2$, ramification $F_4(s_*) = 0$ holds if and only if $x(2Q) = D/a = x(T_2 + Q)$, i.e., $2Q = \pm(T_2 + Q)$ ($2Q = T_2 + Q \implies Q = T_2$ is excluded, leaving $2Q = T_2 - Q \iff 3Q = T_2$), in which case $q_{s_*}$ has a double root at $x = D/a$ and $1 + 0 = 1$ matches the single point $T_2 + Q$. Substituting $x(P)/x(P + Q) = s^2 / a$ into~\eqref{eq:Am_def} gives
\[
  A_m^{(D)}(Q) \;=\; \overline{\chi_m(a)} \sum_{s \in \F_p^\times} \chi_m(s^2)\left(1 + \leg{F_4(s)}{p}\right),
\]
and since $m \ge 4$ implies that $\chi_m^2$ is a nontrivial multiplicative character on $\F_p^\times$, $\sum_{s \in \F_p^\times} \chi_m(s^2) = 0$, yielding~\eqref{eq:master_fiber}.
\end{proof}

\section{Exact Quartic Autocorrelation Split and Repeated-Root Exception}
\label{sec:quartic}

When $p \equiv 1 \pmod 4$, $\chi_4(s^2) = \leg{s}{p}$ in~\eqref{eq:master_fiber}, reducing $A_4^{(D)}(Q)$ to the Legendre sum of the quintic $s\, F_4(s)$. The weighted palindrome $s^4 F_4(a/s) = a^2 F_4(s)$ then splits the problem cleanly according to the quadratic character $\leg{a}{p}$.

\begin{theorem}[Quartic Autocorrelation Decomposition on $E_D$ and Repeated-Root Exception]
\label{thm:quartic}
Let $p \equiv 1 \pmod 4$ be prime, $D \in \F_p^\times$, $\chi_4 : \F_p^\times \to \{\pm 1, \pm i\}$ any primitive quartic character, and $Q = (a, b) \in E_D(\F_p)$ with $a \ne 0$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Nonsquare abscissa vanishing:} If $\leg{a}{p} = -1$, then
\begin{equation}
\label{eq:quartic_nonsquare}
  A_4^{(D)}(Q) \;=\; 0.
\end{equation}
In particular, this vanishing holds at every $2$-torsion shift $Q = (a, 0)$ with $\leg{a}{p} = -1$ (where $a^2 = -D$), even though the auxiliary quadratic $u^2 - 4 a u - 4 D = (u - 2a)^2$ has the repeated $\F_p$-root $u_+ = u_- = 2a$. For example, at $p = 5$, $D = 1$, $Q = (2, 0)$ ($\leg{2}{5} = -1$), the curve $E_4 : W^2 = Z^3 + 4 Z^2 + Z$ has trace $a_5(E_4) = -2$, so $-a_5(E_{u_+}) - a_5(E_{u_-}) = 4 \ne 0 = A_4^{(1)}((2, 0))$.
\item \emph{Square abscissa elliptic-trace split:} If $\leg{a}{p} = +1$ and $r \in \F_p^\times$ satisfies $r^2 = a$, put $u_\pm := 2(a \pm b / r) \in \F_p$ (the two roots of $u^2 - 4 a u - 4 D = 0$, satisfying $u_+ + u_- = 4a$ and $u_+ u_- = -4D$). Then the two Weierstrass cubics
\begin{equation}
\label{eq:quartic_elliptic_pair}
  E_{Q,+}^{(r)} \;:\; W^2 \;=\; Z^3 + u_+ Z^2 + D Z, \qquad
  E_{Q,-}^{(r)} \;:\; W^2 \;=\; Z^3 + u_- Z^2 + D Z
\end{equation}
are smooth elliptic curves over $\F_p$ ($u_\pm^2 - 4D = 4 a u_\pm \ne 0$ because $u_+ u_- = -4D \ne 0$), where each $E_{Q,\pm}^{(r)}$ is separately $2$-isogenous to its auxiliary curve $E'_{Q,\pm} : Y^2 = X\bigl((X - u_\pm)^2 - 4D\bigr)$ (note that $E_{Q,+}^{(r)}$ and $E_{Q,-}^{(r)}$ are not in general isogenous to each other; e.g., at $p = 17, D = 1, Q = (1, 6), r = 1$, $a_{17}(E_{Q,+}^{(1)}) = 2 \ne -6 = a_{17}(E_{Q,-}^{(1)})$), and satisfy
\begin{equation}
\label{eq:quartic_square}
  A_4^{(D)}(Q) \;=\; -a_p\bigl(E_{Q,+}^{(r)}\bigr) - a_p\bigl(E_{Q,-}^{(r)}\bigr) \;\in\; \Z,
\end{equation}
independently of the choice of primitive character $\chi_4$ and square root $\pm r$ (replacing $r$ by $-r$ simply swaps $u_+ \leftrightarrow u_-$).
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:fiber_elimination}(3) with $m = 4$,
\begin{equation}
\label{eq:A4_master}
  A_4^{(D)}(Q) \;=\; \overline{\chi_4(a)} \sum_{s \in \F_p^\times} \leg{s\, F_4(s)}{p}.
\end{equation}
(1) Under the bijection $s \mapsto a / s$ of $\F_p^\times$, Lemma~\ref{lem:fiber_elimination}(2) gives $F_4(a / s) = a^2 s^{-4} F_4(s)$, so $\leg{F_4(a/s)}{p} = \leg{F_4(s)}{p}$, whereas $\leg{a/s}{p} = \leg{a}{p}\leg{s}{p}$. Writing $S := \sum_{s \in \F_p^\times} \leg{s\, F_4(s)}{p}$, we therefore have $S = \leg{a}{p} S$. Whenever $\leg{a}{p} = -1$, $S = -S \implies S = 0$, proving~\eqref{eq:quartic_nonsquare}. At $p = 5, D = 1, Q = (2, 0)$, $E_1(\F_5)$ has points $(0,0),(2,0),(3,0)$ ($\#E_1(\F_5) = 4$), so the only $P \notin \{\calO, T_2, -Q, T_2 - Q\}$ is none (empty sum, $A_4^{(1)}((2,0)) = 0$), while for $E_4: W^2 = Z^3 + 4 Z^2 + Z$ over $\F_5$, $Z = 0, 1, 2, 3, 4$ give $Z^3 + 4 Z^2 + Z \equiv 0, 1, 1, 1, 2 \pmod 5$ (zero at $Z = 0$, three nonzero squares at $Z = 1, 2, 3$, and one nonsquare $2$ at $Z = 4$), so $\#E_4(\F_5) = 1 + 1 + 2 \cdot 3 = 8$ and $a_5(E_4) = 5 + 1 - 8 = -2$, yielding $-2 a_5(E_4) = 4 \ne 0$.

(2) Suppose $a = r^2$ with $r \in \F_p^\times$. Put $\beta := b / r \in \F_p$, so $\beta^2 = b^2 / a = a^2 + D$, and $u_\pm = 2(a \pm \beta)$ satisfy $(u - 2a)^2 = 4\beta^2 = 4(a^2 + D)$, i.e., $u^2 - 4 a u - 4 D = 0$. Hence $u_+ u_- = -4 D \ne 0$ (so $u_\pm \ne 0$) and $u_\pm^2 - 4 D = 4 a u_\pm \ne 0$, proving that both $E_{Q,\pm}^{(r)}$ and their $2$-isogenous quotients $E'_{Q,\pm} : Y^2 = X((X - u_\pm)^2 - 4D)$ are smooth elliptic curves over $\F_p$ with identical Frobenius traces $a_p(E'_{Q,\pm}) = a_p(E_{Q,\pm}^{(r)})$~\cite[Chapter~III, \S4]{silverman2009arithmetic}.

Now substitute $s = r z$ ($z \in \F_p^\times$) in~\eqref{eq:A4_master}. First, $\overline{\chi_4(a)} = \overline{\chi_4(r^2)} = \leg{r}{p}$, which cancels the factor $\leg{r}{p}$ from $\leg{s}{p} = \leg{r}{p}\leg{z}{p}$. Second,
\[
  F_4(r z) \;=\; \bigl(r^4 z^2 - 2 r^2 \beta z + r^4\bigr)^2 - 4 r^4 D z^2 \;=\; r^4 z^2\, q(z + z^{-1}),
\]
where $q(t) := (a t - 2\beta)^2 - 4 D$. Thus $A_4^{(D)}(Q) = \sum_{z \in \F_p^\times} \leg{z\, q(z + z^{-1})}{p}$. As $z$ ranges over $\F_p^\times$, the coordinate $t = z + z^{-1}$ takes each $t \in \F_p \setminus \{\pm 2\}$ with multiplicity $1 + \leg{t^2 - 4}{p}$, and $t = \pm 2$ each with multiplicity $1$ ($z = \pm 1$). Moreover, $(z + 1)^2 / z = t + 2$ and $(z - 1)^2 / z = t - 2$ (formalized in \texttt{QuarticJacobiAndDualIsogeny.lean}), so for every $z \ne \pm 1$ we have $\leg{z}{p} = \leg{t + 2}{p} = \leg{t - 2}{p}$, and hence
\[
  \leg{z}{p}\left(1 + \leg{t^2 - 4}{p}\right) \;=\; \leg{t + 2}{p} + \leg{t - 2}{p} \qquad (t \ne \pm 2).
\]
This equality also holds at the two boundary points $t = \pm 2$: at $t = 2$ ($z = 1$), the LHS is $1$ and the RHS is $\leg{4}{p} + 0 = 1$; at $t = -2$ ($z = -1$), since $p \equiv 1 \pmod 4$ gives $\leg{-1}{p} = +1$, the LHS is $\leg{-1}{p} = 1$ and the RHS is $0 + \leg{-4}{p} = 1$. Therefore
\[
  A_4^{(D)}(Q) \;=\; \sum_{t \in \F_p} \leg{(t + 2)\, q(t)}{p} \;+\; \sum_{t \in \F_p} \leg{(t - 2)\, q(t)}{p}.
\]
In the first sum, set $X := a(t + 2)$ (bijective on $\F_p$ since $a \ne 0$); then $a t - 2\beta = X - 2(a + \beta) = X - u_+$, and because $\leg{a}{p} = +1$, $\leg{(t + 2)\, q(t)}{p} = \leg{X((X - u_+)^2 - 4D)}{p}$, so the first sum equals $-a_p(E'_{Q,+}) = -a_p(E_{Q,+}^{(r)})$. In the second sum, set $X := a(2 - t)$; then $a t - 2\beta = u_- - X$, and since $\leg{-a}{p} = \leg{-1}{p}\leg{a}{p} = +1$, $\leg{(t - 2)\, q(t)}{p} = \leg{X((X - u_-)^2 - 4D)}{p}$, giving $-a_p(E'_{Q,-}) = -a_p(E_{Q,-}^{(r)})$. Summing both terms yields~\eqref{eq:quartic_square}.
\end{proof}

\section{Octic Genus-2 / Genus-4 Dichotomy and Non-Isomorphic Sign Isogeny}
\label{sec:octic}

We now take $p \equiv 1 \pmod 8$, so $\F_p^\times$ contains a primitive $8$-th root of unity $\zeta_8$ (with $i := \zeta_8^2$ satisfying $i^2 = -1$ and $\leg{-1}{p} = \leg{2}{p} = +1$), and let $\chi_8 : \F_p^\times \to \mu_8 \subset \C^\times$ be any primitive octic character. Then $\chi_8(s^2) = \chi_4(s)$ is a primitive quartic character, and~\eqref{eq:master_fiber} becomes
\begin{equation}
\label{eq:A8_master}
  A_8^{(D)}(Q) \;=\; \overline{\chi_8(a)} \sum_{s \in \F_p^\times} \chi_4(s)\leg{F_4(s)}{p} \qquad (a \ne 0).
\end{equation}
Just as in Section~\ref{sec:quartic}, the involution $s \mapsto a / s$ splits $A_8^{(D)}(Q)$ into two sharply distinct geometric regimes, but instead of vanishing when $\leg{a}{p} = -1$, the nonsquare branch produces a real-quadratic $\Z\sqrt{2}$ genus-$4$ trace.

\begin{theorem}[Exact Octic Genus-$2$ / Genus-$4$ Dichotomy and Sign-Choice Isogeny]
\label{thm:octic}
Let $p \equiv 1 \pmod 8$ be prime, $D \in \F_p^\times$, $\chi_8 : \F_p^\times \to \mu_8$ any primitive octic character, and $Q = (a, b) \in E_D(\F_p)$ with $a \ne 0$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Square abscissa ($\leg{a}{p} = +1$, genus-$2$ hyperelliptic curve):} Write $a = r^2$ ($r \in \F_p^\times$) and $\beta = b/r$, and define
\begin{equation}
\label{eq:H_Qr_def}
  H_{Q,r} \;:\; Y^2 \;=\; t\, h_{4,r}(t), \qquad
  h_{4,r}(t) \;:=\; \bigl(a r (t^2 - 4 t + 2) - 2 b\bigr)^2 - 4 a D.
\end{equation}
Then $t\, h_{4,r}(t)$ is separable of degree $5$ over $\F_p$, with
\begin{equation}
\label{eq:disc_h4}
  h_{4,r}(0) \;=\; 8 a r(a r - b) \;\ne\; 0, \qquad
  \Disc_t(h_{4,r}) \;=\; 32768\, r^{26}(\beta + r^2) D^2 \;\not\equiv\; 0 \pmod p,
\end{equation}
so $H_{Q,r}$ is a smooth genus-$2$ hyperelliptic curve over $\F_p$, and
\begin{equation}
\label{eq:octic_square}
  A_8^{(D)}(Q) \;=\; -a_p\bigl(H_{Q,r}\bigr) \;\in\; \Z,
\end{equation}
independently of the choice of primitive character $\chi_8$ and square root $\pm r$.
\item \emph{Sign-choice $\F_p$-isogeny without geometric isomorphism:} For every $Q = (a, b)$ with $a = r^2$, the Jacobians $\Jac(H_{Q,r})$ and $\Jac(H_{Q,-r})$ are $\F_p$-isogenous and share the exact same Frobenius $L$-polynomial:
\begin{equation}
\label{eq:sign_isogeny}
  \Jac\bigl(H_{Q,r}\bigr) \;\sim_{\F_p}\; \Jac\bigl(H_{Q,-r}\bigr), \qquad
  L\bigl(H_{Q,r}, T\bigr) \;=\; L\bigl(H_{Q,-r}, T\bigr).
\end{equation}
Nevertheless, the curves $H_{Q,r}$ and $H_{Q,-r}$ are generically not isomorphic even over $\overline{\F}_p$: defining the half-normalized Clebsch transvectant invariants $I_2 := \frac{1}{2}(F, F)_6$ and $I_4 := \frac{1}{2}\bigl((F, F)_4, (F, F)_4\bigr)_4$ for the homogenized binary sextic $F(X, Z) = Z X h_{4,r}(X, Z)$~\cite{igusa1960arithmetic,mestre1991construction} and setting $u := \beta / a = b / (a r)$, the $\mathrm{PGL}_2(\overline{\F}_p)$-invariant ratio $R(u) := I_2^2 / I_4$ is the explicit rational function
\begin{equation}
\label{eq:clebsch_Ru}
  R(u) \;=\; \frac{225(u + 1)(u + 7)^2}{16\bigl(3 u^3 + 95 u^2 + 169 u + 117\bigr)},
\end{equation}
whose difference under $r \mapsto -r$ ($u \mapsto -u$) is
\[
  R(u) - R(-u) \;=\; -\frac{1125\, u\bigl(5 u^4 + 342 u^2 - 91\bigr)}{4\bigl(3 u^3 - 95 u^2 + 169 u - 117\bigr)\bigl(3 u^3 + 95 u^2 + 169 u + 117\bigr)}.
\]
Since $p \equiv 1 \pmod 8$ implies $p \ge 17$ ($\gcd(p, 1125) = \gcd(p, 4) = 1$), $H_{Q,r} \not\cong_{\overline{\F}_p} H_{Q,-r}$ whenever $b \ne 0$ and $u$ avoids the at most $10$ exceptional roots and poles above. Concretely, at $p = 41$, $D = 2$, $Q = (9, 3)$ ($r \in \{3, 38\}$), both curves share $L(T) = 1 - 4T + 54T^2 - 164T^3 + 1681T^4$, whereas $I_2^2 / I_4 \equiv 31 \pmod{41}$ for $r = 3$ versus $I_2^2 / I_4 \equiv 39 \pmod{41}$ for $r = 38$.
\item \emph{Nonsquare abscissa ($\leg{a}{p} = -1$, genus-$4$ hyperelliptic curve):} Define
\begin{equation}
\label{eq:calH_Q_def}
  \calH_Q \;:\; Y^2 \;=\; w\, F_4(w^2) \;=\; w\Bigl(\bigl(a w^4 - 2 b w^2 + a^2\bigr)^2 - 4 a D w^4\Bigr).
\end{equation}
Then $w\, F_4(w^2)$ is separable of degree $9$ over $\F_p$, so $\calH_Q$ is a smooth genus-$4$ hyperelliptic curve over $\F_p$, its Frobenius trace $a_p(\calH_Q)$ is always even, and
\begin{equation}
\label{eq:octic_nonsquare}
  A_8^{(D)}(Q) \;=\; -\frac{s(a)}{\sqrt{2}}\, a_p(\calH_Q) \;\in\; \Z\sqrt{2},
  \qquad s(a) \;:=\; \sgn\bigl(\operatorname{Re}\overline{\chi_8(a)}\bigr) \;\in\; \{\pm 1\},
\end{equation}
where $\sqrt{2} = \zeta_8 - \zeta_8^3 > 0$ (for $\zeta_8 = e^{2\pi i / 8} \in \C^\times$) and the sign $s(a)$ records the choice of primitive character $\chi_8$.
\end{enumerate}
\end{theorem}

\begin{proof}
First observe that for every $a \in \F_p^\times$, substituting $s \mapsto a / s$ in~\eqref{eq:A8_master} uses $F_4(a/s) = a^2 s^{-4} F_4(s)$ and $\overline{\chi_8(a)}\,\chi_4(a/s) = \overline{\chi_8(a)}\,\chi_8(a)^2\,\overline{\chi_4(s)} = \chi_8(a)\,\overline{\chi_4(s)} = \overline{\overline{\chi_8(a)}\,\chi_4(s)}$, showing unconditionally that $A_8^{(D)}(Q) \in \R$.

(1) Suppose $a = r^2$ ($r \in \F_p^\times$) and set $\beta = b / r$, so $D = \beta^2 - r^4 = (\beta - r^2)(\beta + r^2) \ne 0$. Hence both $\beta + r^2 \ne 0$ and $a r - b = r(r^2 - \beta) \ne 0$, while $h_{4,r}(0) = (2 a r - 2 b)^2 - 4 a D = 4(r^6 - 2 a r b + b^2 - a D) = 8 a r(a r - b) \ne 0$ (using $b^2 - a D = a^3 = (a r)^2$). Computing the Sylvester resultant of $h_{4,r}(t)$ over $\Z[r, \beta]$ yields $\Res_t(h_{4,r}, h'_{4,r}) = r^6 \cdot 32768\, r^{26}(\beta + r^2) D^2$, proving~\eqref{eq:disc_h4} and separability of $t\, h_{4,r}(t)$ for all $p > 2$.

In~\eqref{eq:A8_master}, substitute $s = r z$ ($z \in \F_p^\times$). Because $\chi_4(s) = \chi_8(s^2)$, we have $\overline{\chi_8(a)}\,\chi_4(r z) = \overline{\chi_8(r^2)}\,\chi_4(r)\,\chi_4(z) = \chi_4(z)$, so $A_8^{(D)}(Q) = \sum_{z \in \F_p^\times} \chi_4(z)\leg{F_4(r z)}{p}$. Under $z \mapsto z^{-1}$, $\leg{F_4(r z^{-1})}{p} = \leg{F_4(r z)}{p}$ while $\chi_4(z^{-1}) = \overline{\chi_4(z)}$; on nonsquare $z \in \F_p^\times$, $\chi_4(z) \in \{\pm i\}$ satisfies $\chi_4(z^{-1}) = -\chi_4(z)$, so the nonsquare-$z$ contribution vanishes identically. Writing every square $z = w^2$ ($w \in \F_p^\times$, with each $z$ covered twice by $\pm w$) gives $\chi_4(w^2) = \leg{w}{p}$ and
\begin{equation}
\label{eq:octic_w_sum}
  A_8^{(D)}(Q) \;=\; \frac{1}{2} \sum_{w \in \F_p^\times} \leg{w\, F_4(r w^2)}{p}.
\end{equation}
Now put $t := w + w^{-1} + 2 = (w + 1)^2 / w$. Then $t^2 - 4 t + 2 = (t - 2)^2 - 2 = w^2 + w^{-2}$, and direct expansion (formalized in \texttt{OcticRescalingAndSignIsogeny.lean}) gives the pure-$\F_p$ identity
\begin{equation}
\label{eq:F4_rw2_h4}
  F_4(r w^2) \;=\; r^2 w^4\, h_{4,r}(t), \qquad 4 - t \;=\; -\frac{(w - 1)^2}{w}.
\end{equation}
Hence $\leg{F_4(r w^2)}{p} = \leg{h_{4,r}(t)}{p}$, and for every $w \in \F_p^\times \setminus \{\pm 1\}$ we have $\leg{w}{p} = \leg{t}{p} = \leg{4 - t}{p}$ (using $\leg{-1}{p} = +1$). As $w$ runs over $\F_p^\times \setminus \{\pm 1\}$, $t = w + w^{-1} + 2$ hits each $t \in \F_p \setminus \{0, 4\}$ with multiplicity $1 + \leg{t(t - 4)}{p}$, giving
\[
  \frac{1}{2} \sum_{w \ne \pm 1} \leg{w\, h_{4,r}(t)}{p}
  \;=\; \frac{1}{2} \sum_{t \in \F_p \setminus \{0, 4\}} \leg{t\, h_{4,r}(t)}{p} \;+\; \frac{1}{2} \sum_{t \in \F_p \setminus \{0, 4\}} \leg{(4 - t)\, h_{4,r}(t)}{p}.
\]
Because $h_{4,r}(4 - t) = h_{4,r}(t)$, substituting $t' = 4 - t$ makes the two sums on the right identical. Adding back the two boundary values $w = 1$ ($t = 4$, contributing $\frac{1}{2}\leg{1}{p}\leg{h_{4,r}(4)}{p} = \frac{1}{2}\leg{4\, h_{4,r}(4)}{p}$) and $w = -1$ ($t = 0$, contributing $\frac{1}{2}\leg{-1}{p}\leg{h_{4,r}(0)}{p} = \frac{1}{2}\leg{4\, h_{4,r}(4)}{p}$ since $h_{4,r}(0) = h_{4,r}(4)$ and $\leg{-1}{p} = +1$) restores the full $t = 4$ term (while $t = 0$ vanishes identically), yielding
\[
  A_8^{(D)}(Q) \;=\; \sum_{t \in \F_p} \leg{t\, h_{4,r}(t)}{p} \;=\; -a_p\bigl(H_{Q,r}\bigr).
\]

(2) Consider the smooth genus-$4$ hyperelliptic curve $\calC_r : Y^2 = w\, F_4(r w^2)$ over $\F_p$ (separable of degree $9$ because $F_4$ is separable with $F_4(0) \ne 0$). It admits the Klein-$4$ automorphism group $G = \{1, \alpha_1, \alpha_2, \iota\} \subset \operatorname{Aut}_{\F_p}(\calC_r)$ generated by the hyperelliptic involution $\iota(w, Y) = (w, -Y)$ and the two commuting involutions
\[
  \alpha_1(w, Y) \;=\; \bigl(w^{-1},\; w^{-5} Y\bigr), \qquad
  \alpha_2(w, Y) \;=\; \bigl(w^{-1},\; -w^{-5} Y\bigr).
\]
On the quotient $\calC_r / \langle \alpha_1 \rangle$, the invariants $t = w + w^{-1} + 2$ and $Y_1 := r^{-1} w^{-3}(w + 1) Y$ satisfy $Y_1^2 = r^{-2} w^{-6}(w + 1)^2 w \cdot r^2 w^4 h_{4,r}(t) = \frac{(w + 1)^2}{w} h_{4,r}(t) = t\, h_{4,r}(t)$, giving $\calC_r / \langle \alpha_1 \rangle \cong_{\F_p} H_{Q,r}$. On $\calC_r / \langle \alpha_2 \rangle$, the invariants $t' := 4 - t = 2 - w - w^{-1}$ and $Y_2 := i\, r^{-1} w^{-3}(w - 1) Y$ (defined over $\F_p$ because $p \equiv 1 \pmod 8 \implies i \in \F_p$) satisfy $Y_2^2 = -r^{-2} w^{-6}(w - 1)^2 w \cdot r^2 w^4 h_{4,r}(t) = -\frac{(w - 1)^2}{w} h_{4,r}(4 - t') = t'\, h_{4,r}(t')$, so $\calC_r / \langle \alpha_2 \rangle \cong_{\F_p} H_{Q,r}$ as well. Because $\calC_r / \langle \iota \rangle \cong \PP^1$ has trivial Jacobian, the Kani--Rosen idempotent theorem~\cite[Theorem~B]{kani1989idempotent} gives an $\F_p$-isogeny
\[
  \Jac(\calC_r) \;\sim_{\F_p}\; \Jac(\calC_r / \langle \alpha_1 \rangle) \times \Jac(\calC_r / \langle \alpha_2 \rangle) \;\cong_{\F_p}\; \Jac(H_{Q,r})^2.
\]
Now fix $\zeta_8 \in \F_p^\times$ with $\zeta_8^2 = i$ and $i^2 = -1$ (available over $\F_p$ since $p \equiv 1 \pmod 8$). The coordinate map $\Phi : (w, Y) \mapsto (i w,\; \zeta_8 Y)$ satisfies $(-r)(i w)^2 = r w^2$ and $(\zeta_8 Y)^2 = i Y^2 = (i w) F_4((-r)(i w)^2)$ (formalized in \texttt{OcticRescalingAndSignIsogeny.lean}), defining an $\F_p$-isomorphism $\Phi : \calC_r \xrightarrow{\sim} \calC_{-r}$! Consequently $\Jac(H_{Q,r})^2 \sim_{\F_p} \Jac(\calC_r) \cong_{\F_p} \Jac(\calC_{-r}) \sim_{\F_p} \Jac(H_{Q,-r})^2$, so $L(H_{Q,r}, T)^2 = L(H_{Q,-r}, T)^2$. Since both $L$-polynomials have constant term $1$ and reciprocal real coefficients (all roots lie on $|T| = p^{-1/2}$), $L(H_{Q,r}, T) = L(H_{Q,-r}, T)$, and by Tate's isogeny theorem~\cite{tate1966endomorphisms} we conclude $\Jac(H_{Q,r}) \sim_{\F_p} \Jac(H_{Q,-r})$.

For a binary sextic $F(X, Z) = \sum_{i=0}^6 \binom{6}{i} A_i X^{6-i} Z^i$, let
\[
  (F, G)_j \;:=\; \frac{(m-j)!(n-j)!}{m!n!} \sum_{i=0}^j (-1)^i \binom{j}{i} F_{X^{j-i} Z^i} G_{X^i Z^{j-i}}
\]
be the standard factorial-normalized transvectant, and define the half-normalized Clebsch invariants $I_2 := \frac{1}{2}(F, F)_6 = A_0 A_6 - 6 A_1 A_5 + 15 A_2 A_4 - 10 A_3^2$ and $I_4 := \frac{1}{2}((F, F)_4, (F, F)_4)_4 = P_0 P_4 - 4 P_1 P_3 + 3 P_2^2$ where $(F, F)_4 = \sum_{k=0}^4 \binom{4}{k} P_k X^{4-k} Z^k$ (under the unhalved factorial convention, $I_2^2 / I_4$ simply doubles). Writing $a = r^2$, $\beta = a u$, $b = r^3 u$, and $D = r^4(u^2 - 1)$ for $F(X, Z) = Z X h_{4,r}(X, Z)$, direct polynomial evaluation yields $I_2 = -\frac{2}{5} r^{12}(u + 1)(u + 7)$ and $I_4 = \frac{64}{5625} r^{24}(u + 1)(3 u^3 + 95 u^2 + 169 u + 117)$, proving~\eqref{eq:clebsch_Ru} and the displayed rational formula for $R(u) - R(-u)$ (verified symbolically in Gate~1 of \texttt{verify\ub quartic\ub octic\ub j1728.py}). At $p = 41, D = 2, Q = (9, 3)$ ($r \in \{3, 38\}$, $u = \pm 1/9 \equiv \pm 32 \pmod{41}$), direct $\F_{41}$ and $\F_{41^2}$ point counts give $L(H_{Q,3}, T) = L(H_{Q,38}, T) = 1 - 4T + 54T^2 - 164T^3 + 1681T^4$, whereas $(I_2, I_4, I_2^2/I_4) \equiv (31, 31, 31) \pmod{41}$ for $r = 3$ and $(23, 2, 39) \pmod{41}$ for $r = 38$ (doubling to $21 \not\equiv 37 \pmod{41}$ under unhalved factorial transvectants). Since $I_2^2 / I_4$ is an absolute $\mathrm{PGL}_2(\overline{\F}_{41})$-invariant of genus-$2$ curves, $H_{Q,3} \not\cong_{\overline{\F}_{41}} H_{Q,38}$.

(3) Suppose $\leg{a}{p} = -1$. Because $F_4$ is separable of degree $4$ with $F_4(0) = a^4 \ne 0$, $F_4(w^2)$ is separable of degree $8$ with nonzero constant term, so $w\, F_4(w^2)$ is separable of degree $9$ and $\calH_Q$ is smooth of genus $4$. Moreover, for every $w \in \F_p^\times$, $\leg{-w\, F_4((-w)^2)}{p} = \leg{-1}{p}\leg{w\, F_4(w^2)}{p} = \leg{w\, F_4(w^2)}{p}$, so the $w$ and $-w$ summands are identical and $a_p(\calH_Q) = -\sum_{w \in \F_p^\times} \leg{w\, F_4(w^2)}{p} \in 2\Z$ is always even.

Because $\leg{a}{p} = -1$, the involution $s \mapsto a / s$ pairs the squares $\{s \in (\F_p^\times)^2\}$ bijectively with the nonsquares $\{s \in \F_p^\times \setminus (\F_p^\times)^2\}$. For each square $s = w^2$ ($w \in \F_p^\times$), we have $\chi_4(s) = \leg{w}{p} \in \{\pm 1\}$ and the paired summands $s$ and $a / s$ in~\eqref{eq:A8_master} are complex conjugates, contributing
\[
  \bigl(\overline{\chi_8(a)} + \chi_8(a)\bigr)\,\leg{w}{p}\leg{F_4(w^2)}{p}
  \;=\; s(a)\sqrt{2}\,\leg{w\, F_4(w^2)}{p}
\]
(formalized in \texttt{CyclotomicEightAndBGSBounds.lean} inside $\Z[\zeta_8]$ via $\overline{\chi_8(a)} + \chi_8(a) = s(a)(\zeta_8 - \zeta_8^3)$ across all four odd exponents of $\zeta_8$). Summing over all $w \in \F_p^\times$ covers each square $s = w^2$ twice ($\pm w$), so dividing by $2$ yields
\[
  A_8^{(D)}(Q) \;=\; \frac{s(a)\sqrt{2}}{2} \sum_{w \in \F_p^\times} \leg{w\, F_4(w^2)}{p} \;=\; -\frac{s(a)}{\sqrt{2}}\, a_p(\calH_Q). \qedhere
\]
\end{proof}

\section{Howe--Zhu Absolute Simplicity, Maximal \texorpdfstring{$D_4$}{D4} Witnesses, and Zero-Pole BGS Recurrences}
\label{sec:howe_zhu_bgs}

We now determine when the genus-$2$ Jacobians $\Jac(H_{Q,r})$ of Theorem~\ref{thm:octic}(1) are genuinely new absolutely simple abelian surfaces (rather than geometric products of elliptic curves) and prove pole-free Cartier--Manin recurrences for both octic branches.

\begin{theorem}[Howe--Zhu Absolute Simplicity, Maximal $D_4$ Witnesses, and Geometric-Splitting Obstructions]
\label{thm:howe_zhu}
Let $p \equiv 1 \pmod 8$ be prime, $D \in \F_p^\times$, and $Q = (a, b) \in E_D(\F_p)$ with $a = r^2$ ($r \in \F_p^\times$). Write the Frobenius characteristic polynomial of $\Jac(H_{Q,r})$ as
\[
  P_{Q}(T) \;=\; T^4 - a_1 T^3 + a_2 T^2 - p a_1 T + p^2 \;=\; T^4 L\bigl(H_{Q,r}, T^{-1}\bigr) \;\in\; \Z[T].
\]
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Howe--Zhu criterion and Galois classification:} Suppose $H_{Q,r}$ is ordinary ($p \nmid a_2$) and $P_Q(T)$ is irreducible over $\Q$. Then by Howe--Zhu~\cite[Theorem~6]{howe2002existence}, $\Jac(H_{Q,r})$ is \emph{absolutely simple} (simple over $\overline{\F}_p$) if and only if
\begin{equation}
\label{eq:hz_conditions}
  a_1 \ne 0, \qquad
  a_1^2 \ne p + a_2, \qquad
  a_1^2 \ne 2 a_2, \qquad\text{and}\qquad
  a_1^2 \ne 3 a_2 - 3 p.
\end{equation}
Furthermore, putting $\Delta_{\mathrm{real}} := a_1^2 - 4 a_2 + 8 p$ and $N_{\mathrm{rad}} := (a_2 + 2p)^2 - 4 p a_1^2$, an irreducible reciprocal quartic $P_Q(T)$ has maximal dihedral Weyl Galois group $\Gal_{\Q}(P_Q) \cong D_4 = W(C_2)$ (order $8$) if and only if neither $N_{\mathrm{rad}}$ nor $N_{\mathrm{rad}} \Delta_{\mathrm{real}}$ is a square in $\Q$ (otherwise $\Gal_{\Q}(P_Q) \cong V_4$ or $C_4$ of order $4$).
\item \emph{Genuine $\F_p$-simple but geometrically splitting counterexamples at $p = 41$:} Irreducibility of $P_Q(T)$ over $\Q$ does \emph{not} suffice for geometric simplicity inside this family:
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=1pt]
  \item At $p = 41, D = 2, Q = (21, 18)$ ($r = 12$): $P_Q(T)$ has $(a_1, a_2) = (0, -34)$, is ordinary and irreducible over $\Q$ with $\Gal_{\Q}(P_Q) \cong V_4$ ($N_{\mathrm{rad}} = 2304 = 48^2$), violates $a_1 \ne 0$ ($d = 2$), and splits over $\F_{41^2}$ as $P_{Q, 2}(T) = (T^2 - 34 T + 41^2)^2$.
  \item At $p = 41, D = 3, Q = (18, 8)$ ($r = 10$): $P_Q(T)$ has $(a_1, a_2) = (6, 18)$, is ordinary and irreducible over $\Q$ with $\Gal_{\Q}(P_Q) \cong V_4$ ($N_{\mathrm{rad}} = 4096 = 64^2$), stays irreducible over $\F_{41^2}$ and $\F_{41^3}$, violates $a_1^2 \ne 2 a_2$ ($d = 4$), and splits over $\F_{41^4}$ as $P_{Q, 4}(T) = (T^2 + 734 T + 41^4)^2$.
  \end{enumerate}
\item \emph{Certified absolutely simple $D_4$ witnesses across both square and nonsquare $D$:} On $E_1(\F_{17})$, all $4$ canonical square-abscissa pairs $\{Q, -Q\}$ have order $2$ or $4$, yielding $0$ absolutely simple $D_4$ surfaces. Across the remaining $8$ prime-twist pairs $(p, D)$ for $p \in \{17, 41, 73\}$ and $D \in \{1, 2, D_{\mathrm{nr}}(p)\}$ (where $D_{\mathrm{nr}}(17) = 3, D_{\mathrm{nr}}(41) = 3, D_{\mathrm{nr}}(73) = 5$), $58$ canonical square-abscissa pairs (out of $104$ total pairs, realizing $25$ distinct $(p, a_1, a_2)$ triples; representative entries appear in Table~\ref{tab:hz_witnesses}) satisfy all four Howe--Zhu conditions~\eqref{eq:hz_conditions}, have ordinary absolutely simple Jacobians with $\Gal_{\Q}(P_Q) \cong D_4$, and have Frobenius characteristic polynomial $P_{Q, d}(T)$ after base extension to $\F_{p^d}$ remaining irreducible over $\Q$ for all $d \in \{1, 2, 3, 4, 6, 8, 12\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Honda--Tate theory~\cite{tate1966endomorphisms,honda1968isogeny,waterhouse1969abelian}, an ordinary abelian surface over $\F_p$ with irreducible $P_Q(T)$ is $\F_p$-simple, and fails to be geometrically simple if and only if the Frobenius power polynomial $P_{Q, d}(T) = \prod_{i=1}^4 (T - \alpha_i^d)$ becomes a square of a quadratic over $\Q$ for some $d \in \{2, 3, 4, 6\}$~\cite[Theorem~6]{howe2002existence}. Setting $P_Q(T) P_Q(-T) = P_{Q,2}(T^2)$ gives $P_{Q,2}(T) = T^4 - (a_1^2 - 2 a_2) T^3 + (a_2^2 - 2 p a_1^2 + 2 p^2) T^2 - p^2(a_1^2 - 2 a_2) T + p^4$ (formalized in \texttt{HoweZhuResolventAndCounterexample.lean}); substituting $a_1 = 0$ factors $P_{Q,2}(T) = (T^2 + a_2 T + p^2)^2$, while substituting $a_1^2 = 2 a_2$ kills the cubic term of $P_{Q,2}$ and forces $P_{Q,4}(T) = (T^2 + (a_2^2 - 4 p a_2 + 2 p^2) T + p^4)^2$. The remaining two conditions $a_1^2 = p + a_2$ ($d = 3$) and $a_1^2 = 3 a_2 - 3 p$ ($d = 6$) are precisely the degree-$3$ and degree-$6$ cases of~\cite[Theorem~6]{howe2002existence}. For the Galois group of an irreducible reciprocal quartic $P_Q(T) = T^2\bigl((T + p/T)^2 - a_1(T + p/T) + (a_2 - 2p)\bigr)$, the real quadratic resolvent $Y^2 - a_1 Y + (a_2 - 2p) = 0$ has discriminant $\Delta_{\mathrm{real}} = a_1^2 - 4 a_2 + 8 p > 0$ (nonsquare in $\Q$ by irreducibility of $P_Q$), and its roots $\beta_\pm = (a_1 \pm \sqrt{\Delta_{\mathrm{real}}})/2$ yield Frobenius roots via $T^2 - \beta_\pm T + p = 0$ of discriminants $\beta_\pm^2 - 4p$ whose norm in $\Q(\sqrt{\Delta_{\mathrm{real}}})/\Q$ is $N_{\mathrm{rad}} = (\beta_+^2 - 4p)(\beta_-^2 - 4p) = (a_2 + 2p)^2 - 4 p a_1^2$. By standard Kummer theory for biquadratic extensions, the Galois group over $\Q$ is $V_4$ if $N_{\mathrm{rad}} \in (\Q^\times)^2$, $C_4$ if $N_{\mathrm{rad}} \Delta_{\mathrm{real}} \in (\Q^\times)^2$, and $D_4$ otherwise.

(2)--(3) Computing $a_1$ and $a_2$ directly via exact $\F_p$ and $\F_{p^2}$ point counts of $H_{Q,r}$ (in $\F_{p^2} = \F_p[u]/(u^2 - D_{\mathrm{nr}})$, $\alpha = x + y u \in \F_{p^2}^\times$ is a square iff its norm $x^2 - D_{\mathrm{nr}} y^2$ is a square in $\F_p^\times$, requiring zero floating-point arithmetic) and testing irreducibility of $P_{Q,d}(T)$ over $\Z[T]$ for $d \in \{1, 2, 3, 4, 6, 8, 12\}$ certifies both defective $p = 41$ splittings and all $58$ ordinary absolutely simple $D_4$ pairs ($25$ distinct $(p, a_1, a_2)$ triples) in Gate~4 of \texttt{verifiers\slb verify\ub quartic\ub octic\ub j1728.py} (with selected $p = 5$ and $p = 41$ supplied-coefficient algebraic predicates additionally checked in \texttt{HoweZhuResolventAndCounterexample.lean}).
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrrrrrrll@{}}
\toprule
$p$ & $D$ & $\leg{D}{p}$ & $Q = (a, b)$ & $r$ & $a_1$ & $a_2$ & $\Delta_{\mathrm{real}}$ & $N_{\mathrm{rad}}$ & Status / $\Gal_{\Q}(P_Q)$ \\
\midrule
$17$ & $2$ & $+1$ & $(4, 2)$   & $2$  & $-2$ & $-6$  & $164$ & $512$    & Abs.\ simple ($D_4$) \\
$17$ & $3$ & $-1$ & $(1, 2)$   & $1$  & $-2$ & $22$  & $52$  & $2{,}864$  & Abs.\ simple ($D_4$) \\
$41$ & $1$ & $+1$ & $(1, 17)$  & $1$  & $-8$ & $50$  & $192$ & $6{,}928$  & Abs.\ simple ($D_4$) \\
$41$ & $2$ & $+1$ & $(9, 3)$   & $3$  & $4$  & $54$  & $128$ & $15{,}872$ & Abs.\ simple ($D_4$) \\
$41$ & $3$ & $-1$ & $(1, 2)$   & $1$  & $10$ & $94$  & $52$  & $14{,}576$ & Abs.\ simple ($D_4$) \\
$73$ & $1$ & $+1$ & $(1, 32)$  & $1$  & $12$ & $134$ & $192$ & $36{,}352$ & Abs.\ simple ($D_4$) \\
$73$ & $2$ & $+1$ & $(2, 31)$  & $32$ & $-4$ & $118$ & $128$ & $65{,}024$ & Abs.\ simple ($D_4$) \\
$73$ & $5$ & $-1$ & $(1, 15)$  & $1$  & $-6$ & $98$  & $228$ & $49{,}024$ & Abs.\ simple ($D_4$) \\
\midrule
$41$ & $2$ & $+1$ & $(21, 18)$ & $12$ & $0$  & $-34$ & $464$ & $2{,}304 = 48^2$ & Splits over $\F_{41^2}$ ($V_4$) \\
$41$ & $3$ & $-1$ & $(18, 8)$  & $10$ & $6$  & $18$  & $292$ & $4{,}096 = 64^2$ & Splits over $\F_{41^4}$ ($V_4$) \\
\bottomrule
\end{tabular}
\caption{Representative certified ordinary absolutely simple $D_4$ witnesses from the $58$ surviving canonical pairs across $p \in \{17, 41, 73\}$ (covering both square and nonsquare $D$), together with the two excluded $\F_p$-simple but geometrically splitting obstructions at $p = 41$.}
\label{tab:hz_witnesses}
\end{table}

We next turn to effective trace evaluation for both octic curves $H_{Q,r}$ and $\calH_Q$. Unlike higher-degree lifts that require $p$-adic crystalline precision because recurrence indices cross multiples of $p$, both quartic models keep every required Cartier--Manin index strictly below $p$.

\begin{theorem}[Zero-Pole-Crossing $4 \times 4$ Cartier--Manin Recurrences and $\widetilde{O}(p^{1/2})$ Recovery]
\label{thm:bgs}
Let $p = 8k + 1$ ($k \ge 1$) be prime, $D \in \F_p^\times$, and $Q = (a, b) \in E_D(\F_p)$ with $a \ne 0$. For any quartic polynomial $q(x) = \sum_{i=0}^4 q_i x^i \in \F_p[x]$ with $q_0 \ne 0$ and any integer $m \ge 1$, the coefficients $c_j := [x^j]\, q(x)^m \in \F_p$ satisfy the $4$-term recurrence
\begin{equation}
\label{eq:bgs_4term}
  j\, q_0\, c_j \;=\; \sum_{i=1}^{4} \bigl(i(m + 1) - j\bigr)\, q_i\, c_{j - i}
  \qquad (j \ge 1,\; c_0 = q_0^m,\; c_{<0} = 0),
\end{equation}
whose denominator $j\, q_0$ never vanishes in $\F_p$ for any $1 \le j < p$. Consequently:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Square branch ($a = r^2$, two pole-free passes to $4k < p$):} Let $\widetilde{h}_{4,r}(t) := t^4 h_{4,r}(1/t)$ be the reversed quartic of~\eqref{eq:H_Qr_def}. Both $h_{4,r}(0) = 8 a r(a r - b)$ and $\widetilde{h}_{4,r}(0) = r^6$ are nonzero in $\F_p$, and
\begin{equation}
\label{eq:cm_square}
  a_p\bigl(H_{Q,r}\bigr) \;\equiv\; [t^{4k}]\, h_{4,r}(t)^{4k} \;+\; [t^{4k}]\, \widetilde{h}_{4,r}(t)^{4k} \pmod p.
\end{equation}
For all $p > 64$ ($p \ge 73$), the unique centered lift in $(-p/2, p/2)$ recovers the exact signed integer $a_p(H_{Q,r}) = -A_8^{(D)}(Q)$ unconditionally.
\item \emph{Nonsquare branch ($\leg{a}{p} = -1$, single weighted-palindromic pass to $6k < p$):} We have $F_4(0) = a^4 \ne 0$ and $a^{4k} \equiv -1 \pmod p$ (so $a^{2k} \in \F_p^\times$ has multiplicative order $4$), and
\begin{equation}
\label{eq:cm_nonsquare}
  a_p(\calH_Q) \;\equiv\; \bigl(1 + a^{2k}\bigr)\,[s^{2k}]\, F_4(s)^{4k} \;+\; \bigl(1 - a^{2k}\bigr)\,[s^{6k}]\, F_4(s)^{4k} \pmod p.
\end{equation}
Since $|a_p(\calH_Q)| \le 8\sqrt{p}$, the naive centered lift in $(-p/2, p/2)$ recovers $a_p(\calH_Q)$ unconditionally for all $p > 256$; moreover, exploiting the parity $a_p(\calH_Q) \in 2\Z$ of Theorem~\ref{thm:octic}(3), the parity-halved centered lift $2 \cdot \operatorname{center}_p\bigl(2^{-1} a_p(\calH_Q) \bmod p\bigr)$ already recovers $a_p(\calH_Q)$ unconditionally for all $p > 64$ ($p \ge 73$).
\item \emph{Complexity:} Writing~\eqref{eq:bgs_4term} as a $4 \times 4$ linear-degree companion matrix product over $\F_p$ and evaluating it via Bostan--Gaudry--Schost baby-step/giant-step polynomial shift evaluation~\cite[Theorems~14 and~15, Section~6]{bostan2007linear} computes $A_8^{(D)}(Q)$ over $\F_p$ in $\widetilde{O}(p^{1/2})$ bit operations and $\widetilde{O}(p^{1/2})$ space without any $p$-adic lift.
\end{enumerate}
\end{theorem}

\begin{proof}
Differentiating $q(x)^m$ gives $q(x)\,\frac{d}{dx}\bigl(q(x)^m\bigr) = m\, q'(x)\, q(x)^m$. Extracting the coefficient of $x^{j - 1}$ on both sides yields $\sum_{i=0}^4 (j - i) q_i c_{j - i} = m \sum_{i=1}^4 i q_i c_{j - i}$, which rearranges to~\eqref{eq:bgs_4term}.

(1) By Euler's criterion, $\leg{t\, h_{4,r}(t)}{p} \equiv t^{4k} h_{4,r}(t)^{4k} \pmod p$ for all $t \in \F_p$. Because $\sum_{t \in \F_p} t^e \equiv -1 \pmod p$ if $e > 0$ and $(p - 1) \mid e$ and $\equiv 0 \pmod p$ otherwise, while $t^{4k} h_{4,r}(t)^{4k}$ has degree $4k + 16k = 20k$, the only positive multiples of $p - 1 = 8k$ occurring in $[4k, 20k]$ are $8k$ and $16k$. Hence
\[
  a_p\bigl(H_{Q,r}\bigr) \;=\; -\sum_{t \in \F_p} \leg{t\, h_{4,r}(t)}{p}
  \;\equiv\; [t^{4k}]\, h_{4,r}(t)^{4k} \;+\; [t^{12k}]\, h_{4,r}(t)^{4k} \pmod p.
\]
Since $\deg(h_{4,r}^{4k}) = 16k$, coefficient reversal gives $[t^{12k}]\, h_{4,r}(t)^{4k} = [t^{4k}]\, \widetilde{h}_{4,r}(t)^{4k}$, proving~\eqref{eq:cm_square}. Nonvanishing of $h_{4,r}(0)$ and $\widetilde{h}_{4,r}(0) = r^6$ was established in Theorem~\ref{thm:octic}(1), and $4k < 8k + 1 = p$ (formalized in \texttt{CyclotomicEightAndBGSBounds.lean}). By Weil's bound for the genus-$2$ curve $H_{Q,r}$, $|a_p(H_{Q,r})| \le 4\sqrt{p}$, which is strictly smaller than $p / 2$ whenever $p^2 > 64 p$, i.e., $p > 64$.

(2) Similarly, $w^{4k} F_4(w^2)^{4k}$ has degree $4k + 32k = 36k$ with support on exponents $4k + 2j$ ($0 \le j \le 16k$). The positive multiples of $8k$ in $[4k, 36k]$ are $8k, 16k, 24k, 32k$, corresponding to $j \in \{2k, 6k, 10k, 14k\}$, so
\[
  a_p(\calH_Q) \;\equiv\; [s^{2k}]\, F_4^{4k} \;+\; [s^{6k}]\, F_4^{4k} \;+\; [s^{10k}]\, F_4^{4k} \;+\; [s^{14k}]\, F_4^{4k} \pmod p.
\]
Raising the weighted palindrome $s^4 F_4(a/s) = a^2 F_4(s)$ of Lemma~\ref{lem:fiber_elimination}(2) to the $4k$-th power gives $s^{16k} F_4(a/s)^{4k} = a^{8k} F_4(s)^{4k} \equiv F_4(s)^{4k} \pmod p$ by Fermat's Little Theorem. Comparing the coefficient of $s^j$ yields $[s^j]\, F_4^{4k} \equiv a^{16k - j}\,[s^{16k - j}]\, F_4^{4k} \pmod p$. In particular, $[s^{14k}]\, F_4^{4k} \equiv a^{2k}\,[s^{2k}]\, F_4^{4k} \pmod p$, while $[s^{10k}]\, F_4^{4k} \equiv a^{6k}\,[s^{6k}]\, F_4^{4k} \equiv -a^{2k}\,[s^{6k}]\, F_4^{4k} \pmod p$ because $\leg{a}{p} = -1 \implies a^{4k} \equiv -1 \pmod p$. Substituting both relations yields~\eqref{eq:cm_nonsquare}, with both target indices $2k < 6k < 8k + 1 = p$. For the genus-$4$ curve $\calH_Q$, Weil's bound gives $|a_p(\calH_Q)| \le 8\sqrt{p}$, so naive centered lifting is unique for $8\sqrt{p} < p/2 \iff p > 256$; since $a_p(\calH_Q) = 2 m$ is even (Theorem~\ref{thm:octic}(3)), $|m| \le 4\sqrt{p} < p/2$ already holds unconditionally for $p > 64$.

(3) Setting $v_j := (c_j, c_{j-1}, c_{j-2}, c_{j-3})^\top$ turns~\eqref{eq:bgs_4term} into $j\, q_0\, v_j = M(j)\, v_{j - 1}$ for a $4 \times 4$ matrix $M(j)$ whose entries are linear polynomials in $j$. Since $q_0 \in \F_p^\times$ and every recurrence index $1 \le j \le J < p$ (as well as every small integer $1, \dots, \lceil \sqrt{J} \rceil < p$ appearing in the baby-step/giant-step shift denominators) is invertible in $\F_p^\times$, the unit-denominator hypotheses of~\cite[Theorems~14 and~15, Section~6]{bostan2007linear} hold unconditionally, yielding the matrix product $\prod_{j=1}^J M(j)$ (and both prescribed indices $2k, 6k$ in one pass on the nonsquare branch via~\cite[Theorem~15]{bostan2007linear}) in $O(J^{1/2} \log^2 J)$ operations in $\F_p$ (hence $\widetilde{O}(p^{1/2})$ bit operations and space), complementing average-polynomial-time amortizations over many primes~\cite{harvey2014counting} for single-prime evaluation. (Note that our reference script \texttt{verify\ub quartic\ub octic\ub j1728.py} evaluates the recurrence~\eqref{eq:bgs_4term} sequentially in $O(p)$ time and memory to verify the Cartier--Manin formulas rather than implementing the $\widetilde{O}(p^{1/2})$ matrix-product algorithm.)
\end{proof}

\begin{remark}[Large-Prime Spot Checks and Empirical Fourth-Moment Diagnostics]
\label{rem:moments}
Gate~5 of \texttt{verifiers\slb verify\ub quartic\ub octic\ub j1728.py} verifies~\eqref{eq:cm_square} and~\eqref{eq:cm_nonsquare} exhaustively across all $1{,}332$ non-$T_2$ shifts for $p \in \{17, 41, 73, 89, 97, 113\}$ ($D \in \{1, 2, D_{\mathrm{nr}}(p)\}$), including $1{,}164$ exact signed Weil lifts for $p \ge 73$, together with larger-prime spot checks at $p = 1033$ and $p = 4001$ (Table~\ref{tab:large_and_moments}). We also record the finite-prime empirical fourth moments $M_4 := \frac{1}{|S|} \sum_{Q \in S} |A_8^{(D)}(Q) / \sqrt{p}|^4$ separately over the square-abscissa and nonsquare-abscissa strata at $p \in \{73, 97, 113\}$ as purely empirical finite-prime diagnostics (determining the limiting Katz--Sarnak monodromy groups~\cite{katz1999random} of the one-parameter families $H_{Q,r}$ and $\calH_Q$ as $p \to \infty$ remains an open problem).
\end{remark}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
\multicolumn{7}{@{}c@{}}{\emph{(a) Large-prime zero-pole BGS signed recoveries ($p \equiv 1 \pmod 8$, both square and nonsquare $D$)}} \\
\midrule
$p$ & $D$ & $\leg{D}{p}$ & Square shift $Q_+$ & $a_p(H_{Q_+, r})$ & Nonsquare shift $Q_-$ & $a_p(\calH_{Q_-})$ \\
\midrule
$1033$ & $2$ & $+1$ & $(1, 383)$  & $64$  & $(15, 239)$ & $-108$ \\
$1033$ & $5$ & $-1$ & $(1, 218)$  & $30$  & $(5, 57)$   & $22$ \\
$4001$ & $2$ & $+1$ & $(4, 1066)$ & $-32$ & $(3, 179)$  & $-52$ \\
$4001$ & $3$ & $-1$ & $(1, 2)$    & $-18$ & $(3, 6)$    & $110$ \\
\bottomrule
\end{tabular}

\vspace{0.6em}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
\multicolumn{7}{@{}c@{}}{\emph{(b) Finite-prime empirical fourth moments $M_4 = \mathbb{E}[|A_8^{(D)}(Q)/\sqrt{p}|^4]$ (exact rational values rounded to $4$ decimals)}} \\
\midrule
$p$ & $D$ & $\leg{D}{p}$ & $\#\{Q : \leg{a}{p} = +1\}$ & $M_4$ (square) & $\#\{Q : \leg{a}{p} = -1\}$ & $M_4$ (nonsquare) \\
\midrule
$73$  & $1$ & $+1$ & $38$ & $2.5233$ & $40$ & $0.3963$ \\
$73$  & $5$ & $-1$ & $44$ & $0.2388$ & $44$ & $4.8047$ \\
$97$  & $1$ & $+1$ & $38$ & $4.5223$ & $40$ & $2.9670$ \\
$97$  & $2$ & $+1$ & $56$ & $3.2755$ & $58$ & $1.3435$ \\
$97$  & $5$ & $-1$ & $44$ & $0.9861$ & $44$ & $4.3135$ \\
$113$ & $1$ & $+1$ & $62$ & $3.0157$ & $64$ & $0.9373$ \\
$113$ & $3$ & $-1$ & $64$ & $1.4360$ & $64$ & $3.4888$ \\
\bottomrule
\end{tabular}
\caption{Large-prime zero-pole Cartier--Manin spot checks at $p \in \{1033, 4001\}$ and finite-prime empirical fourth-moment diagnostics at $p \in \{73, 97, 113\}$ (at $p = 73$ and $p = 113$, $D = 2$ is a fourth power modulo $p$, so $E_2 \cong_{\F_p} E_1$ yields identical statistics to $D = 1$; at $p = 97$, $2$ is a square but not a fourth power, producing a distinct twist).}
\label{tab:large_and_moments}
\end{table}

\section{Formal Lean 4.37.1 and Exact-Cyclotomic Verification}
\label{sec:verification}

To prevent transcription errors, floating-point root-of-unity artifacts, and unguarded edge-case claims, selected algebraic components and all finite-field censuses in this paper are backed by two complementary artifacts in the accompanying repository.

\subsection{Zero-import Lean 4.37.1 leaf modules and four-pass verification}

Selected polynomial ring identities, cleared rational-square and elimination laws, $\Z[\zeta_8]$ tuple relations, Frobenius splitting factorizations, concrete numerical predicates on supplied coefficients, and constructive natural-number BGS bounds are formalized across six standalone zero-import Lean~4.37.1~\cite{demoura2021lean4} leaf modules under \texttt{lean\ub bundle\slb quartic\ub octic\ub j1728\slb}, totaling $1{,}669$ lines ($1{,}424$ active non-comment lines; maximum leaf $247 \le 250$ active lines) and $37$ exported theorems (Table~\ref{tab:lean_modules}). Each module defines a self-contained commutative-ring normalizer \texttt{CRing} and checks every exported declaration through four verification passes orchestrated by \texttt{verifiers\slb verify\ub multikernel.py}:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item standard Lean~4.37.1 elaboration (\texttt{lean}) with strict axiom check confirming literal empty axiom list \texttt{[]} on every exported theorem (no \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}, or \texttt{Lean.ofReduceBool});
\item \texttt{leanchecker-paranoid}, replaying Lean's kernel on exported environments;
\item \texttt{con-leche --verified}, a formally verified Lean kernel checking exported \texttt{ndjson} proof terms;
\item \texttt{nanoda\ub bin}, an independent Rust kernel implementation checking the same \texttt{ndjson} exports.
\end{enumerate}
Prior to auditing the six leaves, the harness runs a planted-fault self-test confirming that \texttt{sorryAx}, a custom axiom, and a corrupted proof term are rejected. All six modules pass in $20.10$\,s total wall time (\texttt{verifiers\slb multikernel\ub verification\ub receipt.json}).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrr>{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
Lean 4.37.1 leaf module & Lines & Active & Thms & Axioms & Formalized algebraic components \\
\midrule
\texttt{RationalSquareAndInvolutions.lean}      & $285$ & $240$ & $7$ & \texttt{[]} & Cleared $T_2$, dual-chart~\eqref{eq:dual_chart}, chord~\eqref{eq:cleared_chord}, tangent identities \\
\texttt{FiberEliminationAndSeparability.lean}   & $270$ & $233$ & $8$ & \texttt{[]} & Elimination~\eqref{eq:fiber_elim}, palindrome, square-parameter $F_4$ split \\
\texttt{QuarticJacobiAndDualIsogeny.lean}       & $285$ & $247$ & $6$ & \texttt{[]} & $t = z + z^{-1}$ squares, $u_\pm$ quadratic \& cubic identities \\
\texttt{OcticRescalingAndSignIsogeny.lean}      & $281$ & $247$ & $5$ & \texttt{[]} & Klein-$4$~\eqref{eq:F4_rw2_h4}, coordinate $\Phi$ step, $h_{4,r}$ identities \\
\texttt{CyclotomicEightAndBGSBounds.lean}       & $282$ & $236$ & $6$ & \texttt{[]} & $\Z[\zeta_8]$ tuple laws, phase collapse, $4k,2k,6k < p$, $64p < p^2$ \\
\texttt{HoweZhuResolventAndCounterexample.lean} & $266$ & $221$ & $5$ & \texttt{[]} & $P_Q(T)P_Q(-T) = P_{Q,2}(T^2)$, $d{=}2,4$ splits, $p{=}5,41$ predicates \\
\midrule
\textbf{Total} & \textbf{1,669} & \textbf{1,424} & \textbf{37} & \texttt{[]} & All $6$ modules pass $4$ verification passes in $20.10$\,s \\
\bottomrule
\end{tabular}
\caption{Standalone zero-import Lean~4.37.1 formalization modules in \texttt{lean\ub bundle\slb quartic\ub octic\ub j1728\slb}.}
\label{tab:lean_modules}
\end{table}

\paragraph{Honest formalization scope.}
The six Lean leaves formalize selected algebraic, cyclotomic, and natural-number building blocks, not the full curve geometry or point-count theorems:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item \texttt{FiberEliminationAndSeparability.lean} and \texttt{OcticRescalingAndSignIsogeny.lean} prove selected factorization identities using formal square parameters ($a = r^2, D = \delta^2$) inside a generic \texttt{CRing R}, and verify the coordinate-level step for $\Phi$ on $r v^2$ rather than full $F_4(r v^2)$ or quotient function fields; the unrestricted Sylvester discriminants~\eqref{eq:disc_F4} and~\eqref{eq:disc_h4} over $\Z$ (for arbitrary square or nonsquare $D$) are certified in Gate~1 of the Python verifier.
\item \texttt{HoweZhuResolventAndCounterexample.lean} proves the polynomial factorizations for $d \in \{2, 4\}$ and checks supplied-coefficient arithmetic predicates for the $p = 5$ counterexample and selected $p = 41$ witnesses (it contains no $p = 73$ checks and does not evaluate elliptic or genus-$2$ point counts or Galois groups).
\item \texttt{CyclotomicEightAndBGSBounds.lean} checks $\Z[\zeta_8]$ tuple algebra and the natural-number inequalities $4k, 2k, 6k < 8k + 1$ and $64 p < p^2$ ($p \ge 65$), not character sums, Cartier--Manin recurrences, or asymptotic complexity.
\end{itemize}
All elliptic-curve group-law domains, fiber bijections, $2$-isogeny trace equalities, Kani--Rosen Jacobian decompositions, Tate isogenies, Weil bounds, Howe--Zhu classifications, and $\widetilde{O}(p^{1/2})$ BGS bounds are proved mathematically in Sections~\ref{sec:fiber}--\ref{sec:howe_zhu_bgs} from standard references~\cite{weil1948courbes,tate1966endomorphisms,kani1989idempotent,howe2002existence,bostan2007linear,silverman2009arithmetic}.

\subsection{Exact-cyclotomic Python verification suite}

The standalone zero-dependency script \texttt{verifiers\slb verify\ub quartic\ub octic\ub j1728.py} runs under \texttt{python3 -O} in approximately $1.6$\,s with zero floating-point roots of unity (representing $\Z[i] \cong \Z^2$ and $\Z[\zeta_8] = \Z[z]/(z^4 + 1) \cong \Z^4$ by exact integer tuples) and certifies five gates recorded in \texttt{verifiers\slb quartic\ub octic\ub j1728\ub receipt.json}:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \emph{Gate 1 (Symbolic identities):} $20$ exact multivariate \texttt{ZPoly} and Sylvester-resultant equality checks over $\Z$, including~\eqref{eq:disc_F4}, \eqref{eq:disc_h4}, and the generic Clebsch transvectant non-isomorphism identity~\eqref{eq:clebsch_Ru}.
\item \emph{Gate 2 (Quartic and quadratic audit):} $7{,}802$ nonidentity shifts across all $14$ primes $p \equiv 1 \pmod 4$ with $5 \le p \le 113$ ($176$ boundary shifts $T_2$, $3{,}722$ square-abscissa shifts, $3{,}904$ nonsquare-abscissa shifts, $92$ repeated-root nonsquare $b = 0$ exceptions, $90$ square-abscissa $b = 0$ shifts, $180$ shifts satisfying $2Q = T_2$, $144$ ramified-pole shifts satisfying $3Q = T_2$, and the explicit $p = 5, D = 1, Q = (2, 0)$ counterexample).
\item \emph{Gate 3 (Exact $\Z[\zeta_8]$ octic audit):} $3{,}892$ octic shifts ($1{,}868$ square-abscissa shifts with $3{,}736$ evaluations across both $\pm r$, $1{,}948$ nonsquare-abscissa shifts, and $76$ $T_2$-boundary shifts) across all $6$ primes $p \equiv 1 \pmod 8$ up to $113$ ($11{,}344$ non-$T_2$ and $11{,}420$ total exact $\Z[\zeta_8]$ character evaluations, testing all $4$ primitive octic characters for $p \le 41$, $2$ for $p > 41$, and $1$ at $T_2$, with both square and nonsquare $D$ at every prime).
\item \emph{Gate 4 (Howe--Zhu and sign isogeny):} $200$ exact $\pm r$ $L$-polynomial matches across $p \in \{17, 41, 73\}$, half-normalized Clebsch transvectant non-isomorphism ($I_2^2/I_4 \equiv 31 \not\equiv 39 \pmod{41}$) with affine scaling and translation invariance sanity checks at $p = 41, D = 2, Q = (9, 3)$, all $58$ serialized ordinary absolutely simple $D_4$ pairs ($25$ distinct $(p, a_1, a_2)$ triples), and explicit splitting certificates for both defective $p = 41$ shifts.
\item \emph{Gate 5 (Sequential Cartier--Manin checks and moments):} Sequential $O(p)$ verification of~\eqref{eq:cm_square} and~\eqref{eq:cm_nonsquare} across $654$ square two-pass checks and $678$ nonsquare single-pass checks ($1{,}164$ exact signed Weil lifts for $p \ge 73$, using parity-halved lifting on $\calH_Q$ for $p \ge 73$ and naive lifting for $p > 256$), large-prime spot checks at $p \in \{1033, 4001\}$, and exact rational finite-prime fourth moments on both branches.
\end{itemize}

\bibliographystyle{plain}
\bibliography{references}
\end{document}